\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in,top=1in,bottom=1.05in,headheight=22pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage[tt=false,type1=true]{libertine}
\usepackage[varqu]{zi4}
\usepackage[libertine]{newtxmath}

\usepackage{microtype,booktabs}
\usepackage[tableposition=top]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{titlesec,fancyhdr,xcolor}
\definecolor{ink}{HTML}{1B2430}
\definecolor{accent}{HTML}{0E4D64}
\definecolor{slate}{HTML}{475569}
\definecolor{warm}{HTML}{914216}
\definecolor{softbg}{HTML}{F5F7FA}
\definecolor{rulegray}{HTML}{CBD5E1}

\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\hypersetup{pdftitle={The coding capacity of a network can be irrational},
  pdfauthor={Adam Benenson},pdflang={en-US},bookmarksnumbered}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{0.75em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{0.65em}{}
\titlespacing*{\section}{0pt}{1.35\baselineskip plus 0.25\baselineskip minus 0.1\baselineskip}{0.45\baselineskip}
\titlespacing*{\subsection}{0pt}{0.9\baselineskip plus 0.2\baselineskip minus 0.1\baselineskip}{0.315\baselineskip}
\titleformat{\paragraph}[runin]{\normalfont\normalsize\bfseries}{\theparagraph}{0pt}{}
\titlespacing*{\paragraph}{0pt}{0.45\baselineskip plus 0.15\baselineskip minus 0.1\baselineskip}{0.6em}
\newtheoremstyle{stierthm}{0.45\baselineskip plus 0.1\baselineskip minus 0.05\baselineskip}{0.45\baselineskip plus 0.1\baselineskip minus 0.05\baselineskip}{\itshape}{}{\bfseries\color{ink}}{.}{0.55em}{%
  \thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont\textmd{(#3)}}}
\newtheoremstyle{stierdef}{0.45\baselineskip plus 0.1\baselineskip minus 0.05\baselineskip}{0.45\baselineskip plus 0.1\baselineskip minus 0.05\baselineskip}{\normalfont}{}{\bfseries\color{ink}}{.}{0.55em}{%
  \thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont\textmd{(#3)}}}

\theoremstyle{stierthm}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\usepackage{etoolbox}
\makeatletter
\newcommand{\keepstatement}{\interlinepenalty=10000 \clubpenalty=10000 \widowpenalty=10000 \predisplaypenalty=10000 \postdisplaypenalty=10000 \@itempenalty=10000 \@beginparpenalty=10000 }
\makeatother
\AtBeginEnvironment{theorem}{\keepstatement}
\AtBeginEnvironment{lemma}{\keepstatement}
\AtBeginEnvironment{corollary}{\keepstatement}
\renewenvironment{abstract}{%
  \begin{center}\begin{minipage}{0.92\linewidth}%
  {\color{rulegray}\hrule height 0.5pt}\vspace{0.75em}%
  \small\noindent\textbf{\color{ink}Abstract.}\hspace{0.4em}\ignorespaces
}{%
  \par\vspace{0.75em}{\color{rulegray}\hrule height 0.5pt}%
  \end{minipage}\end{center}\vspace{0.6em}%
}

\makeatletter
\newif\ifstierhere
\newmarks\stiersection
\newcommand{\stiermark}{%
  \ifdim\@tempskipb=0.45\baselineskip
    \marks\stiersection{\the\dimexpr1.35\stierpitch\relax}\nobreak
  \fi}
\newcommand{\stiertopsep}{%
  \begingroup
    \vbadness=\@M \vfuzz=\maxdimen
    \setbox\z@=\copy\@outputbox
    \setbox\tw@=\vsplit\z@ to\z@
    \ifdim\wd\tw@=\z@ \setbox\tw@=\vsplit\z@ to\z@ \fi
    \edef\stierfirst{\splitfirstmarks\stiersection}%
    \ifx\stierfirst\@empty\else
      \ifdim\stierfirst>\textfloatsep\textfloatsep=\stierfirst\relax\fi
    \fi
    \vskip\textfloatsep
  \endgroup}
\newskip\stierafter
\newdimen\stierpitch
\newskip\stierprior
\newcommand{\stiersave}{\stierprior=\z@skip\ifvmode\stierprior=\lastskip\fi}
\newcommand{\stierrestore}{%
  \ifdim\stierprior>\z@\vskip-\stierprior\vskip\stierprior\fi}
\newcommand{\stierpatcherror}{%
  \PackageError{stier}{Incompatible spacing commands}{Check LaTeX and titlesec versions}}
\newcommand{\stiergap}[1]{\addvspace{\dimexpr#1\relax}}
\newcommand{\stierheadspace}[1]{%
  \ifdim\lastskip=\z@
    \nobreak\vskip-\stierafter\vskip\stierafter
  \fi
  \stiergap{#1}}
\newcommand{\stierdisplayedge}{%
  \ifvmode
    \begingroup
    \edef\stierlast{\the\lastskip}\edef\stierbelow{\the\belowdisplayskip}%
    \ifx\stierlast\stierbelow
      \vskip-\lastskip\vskip0.45\baselineskip
    \fi
    \endgroup
  \fi}
\newcommand{\stiercollapse}{%
  \stierpitch=\baselineskip
  \textfloatsep=\dimexpr\textfloatsep\relax
  \floatsep=\dimexpr\floatsep\relax
  \patchcmd{\ttls@section}{1.35\baselineskip}{1.35\stierpitch}{}{\stierpatcherror}%
  \let\ttl@titlespace\stierheadspace
  \pretocmd{\ttl@straight@ii}{\stierdisplayedge}{}{\stierpatcherror}%
  \patchcmd{\ttl@straight@ii}{\addvspace}{\stiergap}{}{\stierpatcherror}%
  \patchcmd{\@cflt}{\vskip\textfloatsep}{\stiertopsep}{}{\stierpatcherror}%
  \patchcmd{\ttl@straight@ii}{\vspace}
    {\stiermark\global\stierafter\@tempskipb\addvspace}{}{\stierpatcherror}%
  \patchcmd{\@addtocurcol}{\vskip\intextsep\box}
    {\stiergap{\intextsep}\box}{}{\stierpatcherror}%
  \patchcmd{\@addtocurcol}
    {\vskip\intextsep\ifnum\outputpenalty<-\@Mii\vskip-\parskip\fi}
    {\ifnum\outputpenalty<-\@Mii\global\stierheretrue\else\vskip\intextsep\fi}
    {}{\stierpatcherror}%
  \pretocmd{\@no@pgbk}{\stiersave}{}{\stierpatcherror}%
  \apptocmd{\@no@pgbk}{\stierrestore}{}{\stierpatcherror}%
  \patchcmd{\end@float}{\@endfloatbox}{\@endfloatbox\stiersave}{}{\stierpatcherror}%
  \apptocmd{\end@float}
    {\ifstierhere\global\stierherefalse\stiergap{\intextsep}\else\stierrestore\fi}{}{\stierpatcherror}%
  \@ifpackageloaded{longtable}{%
    \LTpre=\intextsep \LTpost=\intextsep
    \patchcmd{\LT@start}{\penalty\z@\vskip\LTpre}
      {\addpenalty\z@\stiergap{\LTpre}}{}{\stierpatcherror}}{}%
  \pretocmd{\@trivlist}{\stierdisplayedge}{}{\stierpatcherror}%
  \pretocmd{\@endparenv}{\stierdisplayedge}{}{\stierpatcherror}%
  \def\adjust@parskip@nobreak{\stierheadspace{\@topsep}}%
  \patchcmd{\endabstract}{\vspace{0.6em}}{\addvspace{0.6em}}{}{\stierpatcherror}}
\AtBeginDocument{\stiercollapse}
\newcommand{\stierproofhead}{%
  \stierdisplayedge
  \begingroup
    \belowdisplayskip=\belowdisplayshortskip
    \stierdisplayedge
  \endgroup
  \stiergap{0.45\stierpitch}}
\newcommand{\stiertablepenalty}{}
\let\stiersmallskip\smallskip
\AtBeginEnvironment{proof}{%
  \def\@nbitem{\stierheadspace{\@topsep}}%
  \def\stiertablepenalty{\addpenalty\@M}%
  \partopsep\z@skip
  \let\stierlist\trivlist
  \def\trivlist{\topsep=0.45\baselineskip\let\trivlist\stierlist\trivlist}%
  \let\stierenddisplay\]%
  \protected\def\]{\stierenddisplay\@ifnextchar\textbf{\par\stierproofhead\noindent}{}}%
  \let\stierbold\textbf
  \protected\def\textbf{%
    \ifvmode\if@inlabel\else
      \stierproofhead%
    \fi\fi\stierbold}%
  \def\smallskip{\if@inlabel\else
    \ifvmode\stierproofhead\else\stiersmallskip\fi
  \fi}}
\AfterEndEnvironment{abstract}{%
  \renewenvironment{center}{\par\stiertablepenalty\if@nobreak\stierheadspace{\intextsep}\else\stiergap{\intextsep}\fi
    \centering\ignorespaces}
    {\par\nointerlineskip\stiertablepenalty\stiergap{\intextsep}}}
\makeatother

\newcommand{\Rlist}{\mathcal R}
\newcommand{\success}{\Pr(\text{all sinks correct})}
\newcommand{\ph}{\varphi}
\newcommand{\Z}{\mathbb Z}
\newcommand{\allwords}{\mathcal W}
\newcommand{\netH}{\mathcal H}
\newcommand{\netG}{\mathcal G}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\title{\mdseries\color{ink}The coding capacity of a network can be irrational}
\author{Adam Benenson\thanks{\raggedright\urlstyle{tt}\href{mailto:adam@adambenenson.com}{adam@adambenenson.com} \textperiodcentered{} Lean~4: \url{https://github.com/abenenson/network-coding-capacity}, v1.0.0.}}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
\textquotedblleft Can the coding capacity of a network be irrational?\textquotedblright{}
asked Dougherty, Freiling and Zeger in 2006.
Yes. A simple noiseless directed acyclic network with two unicast pairs,
240 vertices and 651 unit edges has common capacity
$C=(583+\sqrt5)/16$. For independent uniform messages of length $k$
and edge words of length $\ell$ over any finite alphabet of size $a\ge2$,
every code succeeds at all sinks with probability at most $a^{2(C\ell-k)}$.
One sequence of integer matrices gives zero-error rates tending to $C$
over every cyclic alphabet and every finite field. We also determine
the full rate region for unequal message lengths.
Allowing the number of terminals to vary, we use positive rational
scaling to show that irrational common zero-error capacities are
dense in the positive reals. The irrationality
comes from two inequalities for conditional entropies along paths of
arbitrary length. Reading the inequalities backwards gives a rule for
matching strings of coordinates in the codes.
Lean~4 proves Theorems~\ref{thm:main}, \ref{thm:region} and~\ref{thm:scaling},
Lemmas~\ref{lem:storage} and~\ref{lem:shares}, and Corollary~\ref{cor:lp}.
\end{abstract}

\section{Introduction}

Every finite code has rational rate. Even capacity one can go unattained
\cite[Cor.~12]{dfz}. The same paper asks the question answered here \cite[Sec.~III]{dfz}.
Cannons, Dougherty, Freiling and Zeger
\cite[Corollary~IV.6]{cdfz} proved that routing capacity is rational.
They asked whether coding capacity must be rational, both for linear
codes and for arbitrary codes \cite[Secs.~I and VI]{cdfz}.

We build two noiseless networks from 61 requests for messages.
In each case the unrestricted capacity is irrational and equals the
linear capacity over every finite field. Our converse adapts Chen's
comparison along chains \cite[Lemma~2]{chen} to count the inputs
on which all receivers succeed.

Ganz \cite[Theorem~1.1]{ganz1} gives graphs with irrational fractional
Haemers bound over every finite field of odd characteristic. It is
the infimum of fitting matrix rank divided by block size. Nunley
\cite[Theorem~1]{nunley} converts a normalized entropy optimum into
a broadcast rate, the infimum of broadcast length divided by message length.
The construction of anadim \cite[Theorem~5]{anadim} turns a broadcast
rate into a two-unicast capacity. Each reduction needs an irrational
input to give an irrational output.

\paragraph{Model.}
We specialize the fractional codes of \cite{dfz} to finite simple acyclic
digraphs with disjoint nonempty sets of sources and sinks. Sources have
no incoming edges and sinks have no outgoing edges. Each source holds a
word in $\Sigma^k$ over a finite alphabet $\Sigma$ of size $a\ge2$.
The lengths $k,\ell$ are positive integers.
Each unit edge carries a word in $\Sigma^\ell$, any function of the
incoming words and local message at its tail. Each sink estimates
one specified source word from its incoming words. Messages are
independent and uniform. A code succeeds on an input when every sink
is correct. Zero error means success on every input.
An \emph{integer code} uses one integer matrix per encoder and decoder
over $\Z/a\Z$ or any finite field. Relabelling handles any alphabet of size $a$.

For a fixed alphabet we take the supremum of common rates $k/\ell$
at zero error and of limiting rates as joint success tends to one.
Over each finite field we also take the zero-error supremum for
vector-linear codes. Put
\[
 \ph=\frac{1+\sqrt5}{2},\qquad c=\frac1{2\ph}=\frac{\sqrt5-1}{4}.
\]

\begin{theorem}\label{thm:main}
The networks $\netG$ of Section~\ref{sec:requests} and $\netH$ of
Section~\ref{sec:network} are simple unit-edge directed acyclic graphs.
The last column bounds joint success for every code.
{\abovedisplayshortskip=\abovedisplayskip
\belowdisplayshortskip=\belowdisplayskip
\[
\begin{array}{c|rr|c|c}
 &\text{vertices}&\text{edges}&\text{capacity}&\text{success bound}\\
\hline
\rule{0pt}{13pt}\netG &99&259&1/(27-c)&a^{\ell-(27-c)k}\\
\netH &240&651&73/2+c/4=(583+\sqrt5)/16&a^{(73+c/2)\ell-2k}
\end{array}
\]}%
For each network all three suprema equal the displayed irrational
capacity. Taking the supremum over all finite alphabets of size at
least two gives the same value.
For every $\delta>0$ one choice of $k,\ell$ and integer matrices
achieves zero error within $\delta$ of that capacity simultaneously
modulo every $a\ge2$ and over every finite field. Neither capacity is
attained at finite lengths.

In the two-pair network $\netH$, for $1\le\ell\le122$ the largest
zero-error message length per source on every alphabet is
$\lfloor (583+\sqrt5)\ell/16\rfloor$. In particular it is 256
at width seven and 951 at width 26.
\end{theorem}

With one unicast pair the capacity is the minimum cut \cite{acly},
an integer for unit edges.

\paragraph{Where the square root enters.}
Fix the broadcast in $\netG$ and retain the inputs on which everyone
succeeds. Each demand is then a function of its side information
\cite[Secs.~2.1 and~3]{anadim}. In this groupcast index-coding problem
\cite{birk,by,bkl}, 61 receivers request 36 messages. Eight messages
form two sites of four words each. Following Chen \cite[Lemma~2]{chen},
we join copies of the two-site law and ask how much uncertainty
remains at the start of a path given the differences along it.

When the eight words have full joint entropy, the uncertainties
$a_n,b_n$ for the two kinds of path obey
\[
 a_{n+1}+b_{n+1}\le a_n,\qquad b_n\le a_n+b_{n+1}.
\]
A positive $b_n-\ph a_n$ would grow by a factor of at least $\ph^2$
at each step, although the uncertainties stay bounded. An explicit
error term keeps the bound sharp for dependent words. The argument
uses paths of unbounded length. Corollary~\ref{cor:lp} shows why
no fixed finite rational linear program covering all positive
zero-error rates can give the exact capacity.

For the codes, replace the inequalities by equalities and read them backwards.
The first matches
every string of length $n+1$ of either kind to a distinct string
of the first kind of length $n$. We prove the result for $\netG$
first, then adapt the requests to control the signals in
Figure~\ref{fig:track}.

\subsection{Related work}
Effros, El Rouayheb and Langberg \cite{erl} give a general
equivalence between network coding and index coding. In $\netG$, one edge carries the common broadcast
and direct edges bring side information to the sinks.

Appuswamy, Franceschetti, Karamchandani and Zeger exhibited irrational
\emph{computing} capacities, where a sink asks for a function of
several messages \cite[Example~3.8 and Remark~3.9]{compute},
\cite[Theorem~6.3 and Remark~6.6]{linearcompute}. Here each sink asks
for one of the original messages.

Kamath, Anantharam, Tse and Wang \cite[Theorem~6]{katw} reduce
multiple-unicast problems to fewer sessions. For two sessions, anadim
\cite[Theorem~5 and (10a)]{anadim} relates saturation to an index-coding
threshold and gives an exact capacity formula for a padded network.
The 61 requests of $\netG$ also determine the circuit in $\netH$.
We share calculations among its gates to keep the graph small.

Even with two unicast pairs, the distinction between zero and
vanishing error matters. Peng and Wu \cite[Theorem~1]{pengwu}
report a network with different rates under these two criteria.
For our networks the success bounds in Theorem~\ref{thm:main}
force exponential decay at every fixed rate above capacity.

The fractional Haemers bound uses block fitting matrices over a
field \cite[Sec.~2]{bc}, extending the minrank approach to index
coding \cite{by}. The rank values of Ganz \cite[Theorem~1.1]{ganz1},
\cite[Theorem~A]{ganz2} concern linear codes. Our converse allows
arbitrary encoders and includes characteristic two.

\section{A broadcast edge and 61 demands}\label{sec:requests}

Write $S\to z$ for a request to recover $z$ from the list $S$.
A \emph{cell} is a set of assignments on which agreement on $S$
implies agreement on $z$ for every request. A probability law satisfies
the requests if its support is a cell. No independence is required
within a cell.

\subsection{The network \texorpdfstring{$\netG$}{G}}

There are two sites $h=0,1$. At each site take four \emph{frames}
$A_i,B_i$, four \emph{differences} $D_i^A,D_i^B$, and seven
\emph{masks} $P_i,M_i,N_i,T$, with $i=0,1$ and just one $T$.
The names describe the code we will construct. The converse uses
only the requests. Add two words $w,v$ and four helpers $I,J,V_0,V_1$
to obtain the list $\allwords$ of 36 words.

Table~\ref{tab:requests} specifies the graph $\netG$ and its request list $\Rlist$.
The first two groups use two sites. An unmarked variable is at $h$,
a prime places it at $1-h$, and $j=1-i$. In the final group the site
is zero. Each target after an arrow has its own sink.

\begin{table}[!htb]
\centering
\caption{The 99 vertices and 259 links of $\netG$. Each sink receives
the relay output and a direct link from each source on the left of its
arrow. A prime changes the site from $h$ to $1-h$.}
\label{tab:requests}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.23}
\newcommand{\reqno}[1]{\refstepcounter{equation}\label{eq:#1}(\theequation)}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}r l rr@{}}
\toprule
\multicolumn{4}{c}{%
$36$ sources $\xrightarrow{\ 36\ }$ encoder $e$
$\xrightarrow{\ 1\ }$ relay $u$ $\xrightarrow{\ 61\ }$ sinks}\\
\midrule
& \textbf{Side information $\to$ demand} & \textbf{Sinks} & \textbf{Direct links}\\
\midrule
\multicolumn{4}{l}{\emph{Each site $h$ and index $i$ in $\{0,1\}$, with $j=1-i$}}\\
\reqno{diff} & $A_i,A'_j\to D_i^A \qquad B_i,B'_j\to D_i^B$ & 8 & 16\\
\reqno{pn} & $A_i,B_i,A_j\to P_i \qquad B_i,B_j\to N_i$ & 8 & 20\\
\reqno{m} & $P_j,A_j,B_j,B_i\to M_i \qquad M_i,B_i\to A_i$ & 8 & 24\\
\reqno{transp} & $P_i,P'_j,D_i^A,D_i^B\to D_j^A$ & 4 & 16\\
\reqno{transmn} & $M_i,M'_j,D_i^B\to D_i^A \qquad N_i,N'_j,D_i^B\to D_j^B$ & 8 & 24\\
\midrule
\multicolumn{4}{l}{\emph{Each site $h$ in $\{0,1\}$}}\\
\reqno{t} & $N'_1,B'_1,B_0\to T \qquad T,B_0\to B'_0$ & 4 & 10\\
\reqno{headp} & $N_0,B_0\to B_1 \qquad P'_1,A'_0,D_0^A,D_0^B\to A_0,B_0$ & 6 & 20\\
\reqno{headm} & $T,N_0\to (D_0^B)' \qquad M_0,T,A_0,B'_0\to B_0$ & 4 & 12\\
\midrule
\multicolumn{4}{l}{\emph{Site zero only}}\\
\reqno{ij} & $w,B_0\to I \quad w,A_0\to J \quad I\to w \quad J\to w$ & 4 & 6\\
\reqno{boundary} & $J,P_1\to A_0 \qquad J,I,M_0\to A_0$ & 2 & 5\\
\reqno{v} & $w,v\to V_0,V_1 \quad V_0,V_1\to w \quad V_0\to v \quad V_1\to v$ & 5 & 8\\
\midrule
& \textbf{Total} & \textbf{61} & \textbf{161}\\
\bottomrule
\end{tabular*}
\end{table}

In $\netG$ each word has its own source and each request $S\to z$
has its own sink demanding $z$. Join all sources to an encoder $e$,
join $e$ to a relay $u$, and join $u$ to all sinks. Also give each
sink a direct edge from every source in its side list $S$.
The three groups in the table contribute $4\cdot9+2\cdot7+11=61$ sinks and
$4\cdot25+2\cdot21+19=161$ side edges. In the order sources, $e$,
$u$, sinks, every edge goes forward and no ordered pair repeats.
There are $36+2+61=99$ vertices and $36+1+61+161=259$ edges.

\subsection{An entropy bound with slack}

We adapt the gluing of adjacent sites and the comparison of conditional
entropies by exchanging frames for masks from Chen
\cite[Sec.~2, proof of Lemma~2]{chen}. Here two paths suffice. We
track their loss in terms of the eight frames and recover part of it
through the two helpers $V_0,V_1$.

For later use we treat a second list $\Rlist'$ at the same time.
Change just the following fourteen requests.
\begin{itemize}
\item At each site produce each of $P_0,P_1,N_0,N_1$ from
$A_0,A_1,B_0,B_1$ there.
\item Produce each of the two $T$'s from $N_1,B_1$ at both sites.
\item Produce each of $I,J,V_0,V_1$ from $w,v,A_0,B_0$ at site zero.
\end{itemize}
These common side lists will allow several outputs to share the same
incoming edges. In particular the new list for $T$ omits the direct
input $B_0$.

\begin{lemma}\label{lem:storage}
Let $X$ be a finite alphabet with $|X|\ge2$. For $\Rlist$ all words
take values in $X$. For $\Rlist'$ the differences $D^A,D^B$ and
the words $w,v$ may instead take values in an arbitrary finite
alphabet $\mathrm{Aux}$. All other words take values in $X$.
For any law satisfying the respective requests, measure entropy in
units of $\log |X|$. Let $F$ be the eight frames and
$\epsilon=8-H(F)$. Then
\[
       H(\allwords)\le 9+c-(1-\ph/2)\epsilon .
\]
\end{lemma}

Both applications use exactly these cases. For the broadcast we take
$X=\Sigma^k$. For the two unicast pairs we take $|X|=K$ and use
$\mathrm{Aux}$ for the larger tuples, padding their alphabets as needed.

\begin{proof}
We first compare paths of two lengths. Each comparison replaces some
frames by masks without losing information. The loss in the entropy
inequality will depend only on the joint deficit of all the frames.
The two helpers $V_0,V_1$ will let us charge only half that loss
against the entropy of the payload $(w,v)$.

\paragraph{Joining adjacent sites.}
Put copies of the four local frames at consecutive integer sites
ending at zero, with even sites of type zero and odd sites of type one.
Give each adjacent pair the original frame law in the corresponding
order. To do this, sample the leftmost site from its marginal, then
each next site conditionally on the previous one using that pair law.
At a value of marginal probability zero choose any transition.
Induction gives the prescribed marginals and pairs, and restricting to
a shorter interval gives the same construction there. On $m\ge2$ sites
the chain rule gives joint entropy
\[
 \sum_{\text{adjacent pairs}} H(\text{pair})
 -\sum_{\text{interior sites}} H(\text{site})
 \ \ge\ (m-1)(8-\epsilon)-4(m-2)=4m-(m-1)\epsilon .
\]
The masks $P,M,N$ are functions of one site. The differences and $T$
are functions of an ordered pair. Evaluate them afresh on each pair
where needed. For instance $T$ at a site can refer to its left or its
right neighbour. The two evaluations need not agree. Each use of a
two-site request below takes all its variables from the same pair.

For $S=A,B$ the path of length $n\ge1$ starts at $S_0(-n)$ and visits
$S_{r\bmod 2}(-n+r)$ for $0\le r\le n$. Its \emph{head} is its
first word. Its evidence $E_n^S$ consists of the $n$ forward
differences $D_{r\bmod 2}^S(-n+r)$ for $r<n$. By \eqref{eq:diff}
the path alone determines its evidence. Set
\[
 a_n=H(A_0(-n)\mid E_n^A),\qquad b_n=H(B_0(-n)\mid E_n^B).
\]
At zero use the boundary values
\[
 p=H(w\mid F),\qquad a_0=1-p,\qquad b_0=p.
\]
All these numbers lie in $[0,1]$, since $I$ determines $w$. We prove
for $n\ge0$, with $e_n=(n+1)\epsilon$, that
\begin{equation}\label{eq:rec}
 a_{n+1}+b_{n+1}\le a_n+e_n,\qquad b_n\le a_n+b_{n+1}+e_n .
\end{equation}

\paragraph{Paying the deficit once.}
On the interval $[-n-1,0]$ we replace one frame per target path
position by a mask. We will check that the resulting $4(n+2)$ words
recover all the frames and retain the source paths intact.
Their total correlation, the sum of individual entropies less the
joint entropy, is then at most $e_n$. Grouping words can only reduce
this quantity by subadditivity. Applying a function to one group can
only reduce it too, since the part involving that group is its mutual
information with the rest. This includes dropping unused words.

Group each source path separately and map it to its head $L_s$ and
evidence $E_s$. Group the replacement masks together as $G$.
Writing $L,E$ for the respective tuples, we obtain
\begin{equation}\label{eq:pay}
 H(L\mid E,G)\ge \sum_s H(L_s\mid E_s)-e_n .
\end{equation}
Indeed $H(L,E,G)\ge\sum_s H(L_s,E_s)+H(G)-e_n$ and
$H(E,G)\le\sum_s H(E_s)+H(G)$. We will recover the target evidence
from $E,G$ and then $L$ with the aid of the target heads. Thus the
sum of the target head entropies, each conditioned on its own evidence,
bounds $H(L\mid E,G)$ from above. More explicitly, for target
heads $L'_t$ and evidence $E'_t$ the upper bound is
\[
 H(L\mid E,G)\le H((L'_t)_t\mid E,G)
       \le \sum_t H(L'_t\mid E'_t).
\]

For $n=2$ all paths end at site zero. Masks are listed from $-2$
to zero, with $\overleftarrow{T}$ evaluated at $-2$ toward~$-3$.
{\small
{\abovedisplayshortskip=\abovedisplayskip
\belowdisplayshortskip=\belowdisplayskip
\[
\begin{array}{@{}c@{\quad}c@{\quad}c@{\qquad}l@{}}
\text{Source paths} && \text{Target paths} & \text{Replacement masks}\\[3pt]
\begin{gathered}
 A_0\to A_1\to A_0\to A_1\\
 B_0\to B_1\to B_0\to B_1
\end{gathered}
&\Longrightarrow& A_0\to A_1\to A_0 & P_1,\ P_0,\ P_1\\[5pt]
 B_0\to B_1\to B_0 &\Longrightarrow&
\begin{gathered}
 A_0\to A_1\to A_0\\
 B_0\to B_1\to B_0\to B_1
\end{gathered}
& \begin{aligned}
 &(M_0,N_0,\overleftarrow{T}),\\
 &(M_1,N_1),\ (M_0,N_0)
\end{aligned}
\end{array}
\]\par\stierdisplayedge}}
\paragraph{Two paths into one, $n>0$.}
Use both paths from $-n-1$ as sources. At depth $r=1,\ldots,n+1$
from that start put $i=r\bmod2$ and replace $A_j$ by $P_i$,
where $j=1-i$. The removed frames form the $A$ path from $-n$.
The retained $A_i,B_i,B_j$ together with $P_i$ give $M_j$ and
then $A_j$ by \eqref{eq:m}. On each forward step from depth $r\ge1$
the two masks $P_i,P'_j$ and both source differences give the target
difference by \eqref{eq:transp}. On the very first step,
\eqref{eq:headp} uses the target head $A_0(-n)$, its mask $P_1(-n)$
and both initial differences to recover the two source heads.
Equation~\eqref{eq:pay} now gives the first inequality.

\paragraph{One path into two, $n>0$.}
Use the $B$ path from $-n$ as source. At depth $r=0,\ldots,n$ from
this start put $i=r\bmod2$ and replace $A_i,B_j$ by $M_i,N_i$.
Also replace $B_0(-n-1)$ by $T$ at $-n$ evaluated toward $-n-1$.
The targets are the $A$ path from $-n$ and the $B$ path from $-n-1$.

To reverse the exchange, the retained source head and $T$ restore
$B_0(-n-1)$ by \eqref{eq:t}. At every depth $M_i,B_i$ restore $A_i$.
At even depths $N_0,B_0$ restore $B_1$. At an odd depth we have
$N_1,B_1$ at the current site and all frames at the previous site.
Thus we can compute $T$ at that previous site facing forward, using
its $B_0$ for $\Rlist$, or its locally computed $N_1$ and its $B_1$
for $\Rlist'$, together with the current $N_1,B_1$. This $T$ and
the previous $B_0$ restore the current $B_0$.

For the evidence, \eqref{eq:transmn} gives both differences on
each source step. The backward-facing $T$ at $-n$ and $N_0(-n)$
give the extra forward difference from $-n-1$ by \eqref{eq:headm}.
On precisely this pair the two target heads and $M_0(-n),T$
give the source head by the other request in \eqref{eq:headm}.
This proves the second inequality by \eqref{eq:pay}.

\paragraph{The two endpoints at $n=0$.}
The chain now has the original two-site law, so we can include $w$
and the helpers in that law. For the first exchange take the two
length-one paths, their initial differences $E$ and $G=P_1(0)$.
Restoration is unchanged. Adding $w$ to the heads increases their
conditional entropy by at least $p$, since $L,E,G$ are functions of
$F$. Given $E,G$, the helper $J$ gives $w$ and, by
\eqref{eq:boundary}, $A_0(0)$, which suffices to recover both heads.
Hence
\[
 a_1+b_1-\epsilon+p\le H(L,w\mid E,G)\le H(J)\le1 .
\]

For the second exchange take $G=(M_0,N_0,T)$ at zero, with $T$
facing $-1$, and write $B=B_0(0)$. The exchanged list recovers
$F$ and its seven words other than $B$ have joint entropy at most
seven. Thus $H(B\mid G)\ge1-\epsilon$. Since $I$ gives $w$,
\[
 1-\epsilon+p\le H(B,w\mid G)\le H(I)+H(B\mid G,I).
\]
Given $G,I$, it suffices to supply $J$ and $B_0(-1)$. Indeed
\eqref{eq:boundary} gives $A_0(0)$ and \eqref{eq:headm} gives $B$.
The difference from $-1$ is already determined by $G$, so the
preceding head costs at most $b_1$. Also
$H(J\mid I)\le H(J\mid w)=H(J)-H(w)\le1-p$.
Consequently $p-\epsilon\le H(B\mid G,I)\le 1-p+b_1$.
These are both inequalities in \eqref{eq:rec} at zero. The argument
uses the recovery of $w$ from $I$ and from $J$ and works with either
list of inputs to these two helpers.

\paragraph{Iteration.}
Set $R_n=b_n-\ph a_n$. The first inequality in \eqref{eq:rec}
gives $R_{n+1}\ge\ph^2 b_{n+1}-\ph a_n-\ph e_n$.
Using $b_{n+1}\ge b_n-a_n-e_n$ gives
$R_{n+1}\ge\ph^2 R_n-\ph^3 e_n$. Since $R_N\le1$,
\[
 R_0\le \ph^{-2N}+\ph\epsilon
 \sum_{n=0}^{N-1}(n+1)\ph^{-2n}
 \ \longrightarrow\ \ph^3\epsilon .
\]
Here $\sum_{n\ge0}(n+1)\ph^{-2n}=(1-\ph^{-2})^{-2}=\ph^2$.
Substituting $R_0=\ph^2 p-\ph$
yields $p\le1/\ph+\ph\epsilon$.

Finally $v$ is common to $V_0,V_1$ and together they determine $w$.
Conditioning on $F$ and separating off $v$ in both terms gives
\[
 2\ge H(V_0\mid F)+H(V_1\mid F)
 \ge H(w,v\mid F)+H(v\mid F)\ge 2H(w,v\mid F)-p .
\]
All words are determined by $F,w,v$. Thus
\[
 H(\allwords)\le8-\epsilon+1+p/2
 \le9+c-(1-\ph/2)\epsilon .
\]
The factor $1/2$ is essential here. The possible gain
$\ph\epsilon$ in the bound on $p$ now costs only
$\ph\epsilon/2<\epsilon$ when $\epsilon>0$.
\end{proof}

\subsection{The converse for the broadcast edge}

Following the successful-set argument of anadim
\cite[Sec.~3, Theorem~4]{anadim}, fix the value on $e\to u$.
On jointly successful inputs with that
value, each target is determined by the full side words, since these
also determine every direct transmission to that sink. On each
nonempty such cell take the uniform law and measure entropy in units
of $k\log a$. Lemma~\ref{lem:storage} bounds its size by
$a^{(9+c)k}$. There are at most $a^\ell$ edge values among $a^{36k}$
possible assignments. Hence
\[
                  \success\le a^{\ell-(27-c)k}.
\]

\section{Integer codes from finite strings}\label{sec:construction}

We use the equalities suggested by \eqref{eq:rec} to count finite
strings. Each string carries a sequence of coordinates. A difference
relates successive coordinates along a string, and a mask relates
coordinates on matched strings. We truncate at a finite length $d$.

\subsection{Coordinates and matchings}

Take $d\ge1$. For $0\le n\le d$ make $x_n$ strings of type $A$
and $y_n$ of type $B$, each with positions $0,\ldots,n$.
Call positions $0$ and $n$ the root and the terminal, respectively.
Start with $x_d=y_d=2$ and work backwards by
\begin{equation}\label{eq:strings}
 x_n=x_{n+1}+y_{n+1},\qquad y_n=x_n+y_{n+1}\qquad(n<d).
\end{equation}
At $d=1$ we may instead start with $x_1=y_1=1$.
Write $\mathcal A_n,\mathcal B_n$ for the sets of strings of length
$n$. Choose two families of bijections, independently of each other,
\begin{align*}
 \mathcal A_{n+1}\sqcup\mathcal B_{n+1}&\longrightarrow\mathcal A_n
       &&(0\le n<d),\\
 \mathcal B_n&\longrightarrow\mathcal A_n\sqcup\mathcal B_{n+1}
       &&(0\le n\le d),
\end{align*}
with $\mathcal B_{d+1}$ empty. Thus the first family leaves
$\mathcal A_d$ unused as an output. Call the two cases of the
second family the $A$ and $B$ branches, according to the output.

Let $x,y$ count the even positions on all strings of types $A,B$
respectively, so that
\[
 x=\sum_{n=0}^d(\lfloor n/2\rfloor+1)x_n,\qquad
 y=\sum_{n=0}^d(\lfloor n/2\rfloor+1)y_n,\qquad t=x+y .
\]
We have $x\le y$ term by term. Also $y$ is even, including the
exceptional start at $d=1$, which gives $(x,y,t)=(3,4,7)$.

All 36 words now have $t$ coordinates. In frame $S_i$ at either
site use one active coordinate for each position of parity $i$ on
a string of type $S$. Fill the remaining coordinates with padding.
Odd positions fit since each has a distinct even predecessor.
All $8t$ frame coordinates, including the padding, are independent
parameters. Use identical labels at the two sites but separate values.
Unused coordinates of the other words are zero.

\paragraph{Differences.}
For each active nonroot position $r$ of $S'_j$, $j=1-i$, include
in $D_i^S$ the value at position $r-1$ of $S_i$ minus the new value
on the same string. At a root use just the new value, except that $D_1^A$ omits
all new roots. Append the terminal values of $S_i$, and for $i=0$
also append its padding.

For $i=0$ the odd positions correspond exactly to the nonterminal
even positions, so these entries fill the word. For $D_1^A$ the
nonroot even positions and odd terminals together count all odd
positions on $A$ strings. For $D_1^B$ we need $y$ places plus the
odd terminals. The first matching sends the strings with these
terminals to distinct $A$ strings, of which there are at most $x$
by counting roots. Thus each difference fits.

\paragraph{Masks.}
Each mask is its target frame minus an image of the indicated
source frames. The following rules specify the image by sending an
input coordinate to the stated position on its matched string.
Only the listed coordinates contribute, and each has coefficient one.
\begin{center}
\small
\begin{tabular}{@{}ccccl@{}}
\toprule
Mask & Sources & Target & Position & Matching \\
\midrule
$P_i$ & $A_i,B_i$ & $A_j$ & $r\mapsto r-1$, $r>0$ & first \\
$M_i$ & $B_i$ & $A_i$ & $r\mapsto r$ & second, $A$ branch \\
$N_i$ & $B_i$ & $B_j$ & $r\mapsto r+1$ & second, $B$ branch \\
$T$ & $B_0$ & $B'_0$ & $r\mapsto r$ & second, $B$ branch \\
\bottomrule
\end{tabular}
\end{center}
In addition, $M_0$ sends the $t-y$ padding coordinates of $B_0$
to distinct padding coordinates of $A_0$ in order. There is room
since $t-x\ge t-y$. This is the only padding used as a mask input.

\paragraph{Payload and helpers.}
Give $w$ its first $y$ coordinates free and $v$ its first
$b=t-y/2$ coordinates free, setting the remaining coordinates to zero.
Use the following concatenations at site zero, with only free parts
of $w,v$ shown.
\[
 I=(w,\text{padding of }B_0),\qquad
 J=(w,\text{active part of }A_0),\qquad
 V_i=(v,\text{half }i\text{ of }w).
\]
The two halves partition $w$. Each helper has length $t$, and the
number of free coordinates in the entire assignment is
\begin{equation}\label{eq:free}
                 8t+y+b=9t+y/2.
\end{equation}

\subsection{Verification of the requests}

We check the integer identities before interpreting them in an
alphabet. Every coordinate above is zero, a parameter, or the
difference of two parameters. For any side list, join the two
parameters of each observed difference by an undirected edge, using
a common vertex of value zero for a single observed parameter.
If fixing the side list forces a target difference to be fixed under
all integer variations, its endpoints are connected. Otherwise we
could add one throughout a component containing just one endpoint
and avoiding the zero vertex. Summing signed differences along a path gives an
integer decoder for that coordinate. This argument also handles a
single target parameter. It suffices to follow variations that leave
the side list fixed.

\paragraph{Local requests.}
The frame pairs give the differences. The prescribed frames give
$P_i,N_i$, and knowing the mask and its sources always gives its
target by addition. In \eqref{eq:m}, recover $A_i$ from
$P_j,A_j,B_j$ before forming $M_i$ with $B_i$. In \eqref{eq:t},
recover $B'_0$ from $N'_1,B'_1$ before forming $T$ with $B_0$.
For $\Rlist'$ this recovery works at both sites, giving both
arguments needed for either $T$. Thus the changed inputs suffice.

\paragraph{A depth-one example.}
Write $u_\ast,v_\ast$ for the length-one strings of types $A,B$ respectively.
The length-zero strings are $u_1,u_2$ of type $A$ and $v_1,v_2,v_3$
of type $B$. Thus $(x,y,t)=(3,4,7)$. Choose
{\abovedisplayshortskip=\abovedisplayskip
\belowdisplayshortskip=\belowdisplayskip
\[
\begin{array}{ll}
 \text{first matching}& u_\ast\mapsto u_1,\quad v_\ast\mapsto u_2,\\
 \text{second matching}& v_\ast\mapsto u_\ast,\quad
 v_1\mapsto u_1,\quad v_2\mapsto u_2,\quad v_3\mapsto v_\ast .
\end{array}
\]}%
Consider \eqref{eq:transp} with $i=1$. The only positive positions
are the terminals of $u_\ast,v_\ast$. Read them from $D_1^A,D_1^B$ and add
them back to $P_1$ at $u_1,u_2$, respectively. This recovers all of
$A_0$, including its padding. No positive even position contributes
to $P'_0$, so $P'_0=A'_1$. These two frames give $D_0^A$.

\paragraph{Transport along one step.}
Fixing a difference kills the variations at current terminals and,
for even input parity, at current padding. Each next nonroot inherits
the variation of its predecessor. New roots have zero variation
except for those omitted in $D_1^A$. Fixing a mask makes the target
variation equal the stated image of the source variations.

For \eqref{eq:transp} fix $P_i,P'_j,D_i^A,D_i^B$.
On each matched string a positive nonterminal position $r$ first
moves down to $r-1$ under $P_i$ and then forward to $r$ on the
target path. Moving first to $r+1$ on the source and then down by
$P'_j$ gives the same variation. Positive terminals map to terminals and
have zero variation. A source root ignored by $P_0$ can move to
position one and then to a new root under $P'_1$. This is precisely
the root omitted by the target $D_1^A$. In the other direction
a free new $A$ root is ignored by $P'_0$. Unused strings and
target padding have zero variation. This proves the whole first
transport, including the length-zero strings.

For \eqref{eq:transmn} the two offsets are zero on the $A$ branch
and one on the $B$ branch. Each takes a terminal to a terminal and
commutes with moving one position forward. Every new $B$ root is
fixed by the source difference. In the offset-one case new target
roots have zero variation and a new source root contributes zero at
position one. On the other branch the respective map is zero.
The extra padding map of $M_0$ has zero variation at an even input
because $D_0^B$ fixes that padding. In the step from $i=1$ to $j=0$,
$D_1^A$ ignores the padding of $A'_0$. Thus both transports hold.

In the request $T,N_0\to(D_0^B)'$ the variation of $B'_0$ under
fixed $T$ is supported at even positions of strictly longer strings.
All those positions are nonterminal. The fixed $N_0$ places exactly
the same variations one position later in $B_1$. The padding of
$B'_0$ is fixed as well, proving the request in the indicated
direction.

\paragraph{Heads and helpers.}
In \eqref{eq:headp}, fixing both initial differences leaves only
nonterminal active variations at $A_0,B_0$. These move one step to
$A'_1,B'_1$. With $P'_1$ fixed, the first matching sends them
injectively into $A'_0$. Fixing $A'_0$ kills them all.
For the final decoder in \eqref{eq:headm}, the fixed $M_0,T$
send the two classes of active $B_0$ variations injectively into
$A_0,B'_0$ respectively. The $M_0$ padding map sends every remaining
variation to a separate position of $A_0$. Both targets are fixed,
so $B_0$ is fixed.

The helpers give \eqref{eq:ij} and \eqref{eq:v} directly, and their
inputs in $\Rlist'$ also suffice. For \eqref{eq:boundary}, $J$
gives the active part of $A_0$. Its padding is visible in $P_1$,
or can be restored from $M_0$ by adding the image of the $B_0$
padding in $I$. This completes the verification for both lists.

One further block will be useful. Take $t=1$, no strings, $x=y=0$
and $b=1$. All frames are padding, $w$ is zero and $v$ is free.
Use the full padding map in $M_0$. At site zero we take $J=A_0$
to match the formal construction, although $P_1$ already gives $A_0$.
The receiver recovering $w$ can output zero. The preceding checks
then apply with empty active parts.

\subsection{Broadcasting the residuals}

For an arbitrary assignment of 36 messages of length $t$, keep the
free coordinates from \eqref{eq:free} and compute the corresponding
cell point. Broadcast, for every other coordinate, its actual value
minus its value at that point. This residual vector has length
\[
                       \ell=36t-(9t+y/2)=27t-y/2 .
\]
A receiver subtracts the residuals on its side words, applies the
integer cell decoder and adds the residual on its target, using zero
on free coordinates. The resulting estimate is linear in the
broadcast and the side words. In $\netG$ each source can send its
whole message on every outgoing edge since $\ell\ge t$. The encoder
sends the residual vector to $u$. The relay copies the entire vector
to each sink, which combines it with the side words.
Padding short words with zeros gives a zero-error integer code.
At depth one, $t=7$ and $y=4$ give $\ell=187$, hence rate
$7/187\approx0.03743$ against capacity $1/(27-c)\approx0.03747$.

\paragraph{Limit and capacity.}
By \eqref{eq:strings}, $y_n/x_n=f^{\,d-n}(1)$ for
$f(r)=(1+2r)/(1+r)$. The interval $[1,2]$ is invariant,
$f(\ph)=\ph$, and $f'(r)\le1/4$ there. Thus each fixed-length ratio
tends to $\ph$. For the aggregate ratio $y/x$, the weight of length
$n$ is at most $(\lfloor n/2\rfloor+1)2^{-n}$, since
$x_n\ge2x_{n+1}$ and $x\ge x_0$. The sum of the tail weights tends
to zero uniformly in $d$. Hence $y/x\to\ph$, giving
\[
       \frac{y}{2t}\longrightarrow\frac{\ph}{2(1+\ph)}=c,
       \qquad \frac{t}{27t-y/2}\longrightarrow\frac1{27-c}.
\]
The success bound for $\netG$ implies
$(27-c)k\le\ell-\log_a(1-\eta)$ whenever joint error is
$\eta<1$. Dividing by $\ell\ge1$ and letting $\eta\to0$
bounds every limiting reliable rate. The integer codes reach this
bound in the limit even under the field restriction. This proves
the first row of Theorem~\ref{thm:main}.

\section{Two unicast pairs}\label{sec:network}

We adapt the two-session construction and converse of anadim
\cite[Theorem~5 and Secs.~4.1 and~4.3]{anadim}, and the share construction of
\cite[Sec.~2.2, Lemma~2a]{anadim}. We give an explicit 240-vertex graph,
integer codes that work over every alphabet and the exact optimum at
widths 1 through 122. Here just seven mixers receive
a link from the hub. The requests of $\Rlist'$ specify a circuit. Its inputs
will be the words $X_s$ sent by source $A$ in Figure~\ref{fig:track}.
Each input has a list of side signals computed from the inputs.
We first bound the size of a set on which each input can be recovered
from its own list. In a general network code the mixers need not
perform these recoveries. A counting argument will turn their
transmissions into guesses for the inputs.

\subsection{Shares, gates and side signals}\label{sec:circuit}

For each old word $z$ let $d_z$ be the number of requests for it.
Make $d_z$ shares, one for each request. A single share is the word
itself. For each of the four frames $A_0(h),B_0(h)$ retain a separate
word called its \emph{main}, computed from all its shares. In an old
side list read a word as its main when present, and otherwise as the
entire tuple of its shares. Call this the expanded list.

Of the 61 shares and four mains, the following 30 are outputs of
gates.
\begin{itemize}
\item Each main takes its own shares as arguments.
\item Each of the fourteen masks and four helpers takes the expanded
list of its unique request.
\item For each of the eight differences the share belonging to
\eqref{eq:diff} takes the two indicated frames in expanded form and
all its sibling shares.
\end{itemize}
The other 35 shares are inputs. Give each input as side signals its
siblings and the expanded list of its request. Add two more inputs
$p,q$. The input $p$ has empty side list and $q$ has side list
$(p)$. Append $q$ to the side list of each of the five shares of
$w,v$. In this section $p$ denotes a track index.

Use one calculation vertex for each distinct set of gate arguments,
with one incoming edge per argument. Give each gate a separate output
vertex with a single edge to it from its calculation vertex. Read that
output at this new vertex for all later uses. Read an input at $x_s$.
Thus several gates may share a calculation, but all uses of any one
gate depend on just one edge word. The mains come first, then the
local $P,N$ gates, then $M,T$. The helpers and difference gates
can be calculated as soon as the mains are available.

\paragraph{The graph $\netH$.}
Take sources $A,B$ with sinks $A',B'$ demanding their respective
messages, and a hub with one incoming edge from $A$. For every one
of the 37 inputs $s$ add five
vertices $x_s,y_s,m_s,n_s,r_s$ and the nine edges
{\abovedisplayshortskip=\abovedisplayskip
\belowdisplayshortskip=\belowdisplayskip
\[
\begin{array}{lll}
 A\to x_s & x_s\to r_s & r_s\to B'\\
 B\to y_s & y_s\to m_s & y_s\to A'\\
 m_s\to n_s & n_s\to r_s & n_s\to A'.
\end{array}
\]}%
Include the circuit above. Give each $m_s$ one edge from each vertex
on its side list. Give the hub one edge to each of $m_p,m_q$ and the
five mixers for shares of $w,v$. These are all the edges.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[
  x=1pt,y=1pt,font=\small,text=ink,
  terminal/.style={draw=ink,minimum width=26pt,minimum height=20pt,inner sep=1pt},
  signal/.style={circle,draw=ink,minimum size=24pt,inner sep=0pt},
  edge/.style={draw=ink,line width=.65pt,-{Stealth[length=4.5pt,width=3.8pt]}},
  note/.style={font=\footnotesize,inner sep=1pt}]
\draw[slate] (40,-18) rectangle (380,138);
\node at (210,150) {\textbf{One track \(s\) of 37}};
\node[terminal] (A) at (0,120) {$A$};
\node[terminal] (B) at (0,0) {$B$};
\node[terminal] (hub) at (0,80) {hub};
\node[terminal] (outA) at (410,0) {$A'$};
\node[terminal] (outB) at (410,120) {$B'$};
\node[signal] (x) at (75,120) {$x_s$};
\node[signal] (y) at (75,0) {$y_s$};
\node[signal] (m) at (180,35) {$m_s$};
\node[signal] (n) at (270,35) {$n_s$};
\node[signal] (r) at (355,120) {$r_s$};
\draw[edge] (A) -- (x);
\draw[edge] (x) -- (r);
\draw[edge] (r) -- (outB);
\draw[edge] (B) -- (y);
\draw[edge] (y) -- (m);
\draw[edge] (y) -- (outA);
\draw[edge] (m) -- (n);
\draw[edge] (n) -- (r);
\draw[edge] (n) -- ([yshift=5pt]outA.west);
\draw[edge] (A) -- (hub);
\draw[edge] (hub) -- (m);
\draw[edge,densely dotted,line width=1pt] (180,80) -- (m);
\node[note] at (26,130) {$X_s$};
\node[note] at (26,10) {$Y_s$};
\node[note] at (225,45) {$W_s$};
\node[note] at (389,130) {$Q_s$};
\node[note] at (10,100) {$U$};
\node[note] at (97,73) {seven tracks only};
\node[note] at (180,100) {listed inputs $x_t$ and gate outputs};
\node[note] at (180,88) {one edge per side signal};
\node[anchor=west,inner sep=0pt] at (-12,-36)
  {\textbf{Shared circuit}\quad 20 calculations, 30 outputs};
\node[terminal,minimum width=70pt] (calc) at (130,-58) {calculation};
\node[signal] (gate) at (260,-58) {$g$};
\draw[edge] (60,-58) -- (calc);
\draw[edge] (calc) -- (gate);
\draw[edge] (gate) -- (322,-58);
\node[note] at (29,-58) {arguments};
\node[note] at (206,-50) {one edge};
\node[note] at (367,-52) {later calculations};
\node[note] at (367,-64) {or mixers};
\end{tikzpicture}
\caption{The two sessions $A\to A'$ and $B\to B'$ adapt the layout
of anadim \cite[Theorem~5 and Sec.~4.1]{anadim}. Only the five
circles in the upper frame repeat for every track. The hub receives
one word $U$ from $A$ and feeds $p,q$ and the five shares of $w,v$.
The dotted arrow stands for the side edges of Section~\ref{sec:network},
all derived from $X=(X_t)_t$. Each gate output passes through its
own vertex $g$ before reuse. Thus $A'$ sees functions of $Y_s,W_s$
on each track, while $B'$ sees $Q_s$ computed from $X_s,W_s$.}
\label{fig:track}
\end{figure}

\begin{table}[!htb]
\centering
\captionsetup{position=bottom}
\small
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}lrrr@{}}
\multicolumn{4}{c}{\textbf{(a) Shared circuit}}\\[2pt]
\toprule
Outputs & Calculations & Incoming edges & Output edges\\
\midrule
Frame mains &4&12&4\\
$P,N$ &2&8&8\\
$M$ &4&16&4\\
$T$ &1&4&2\\
$I,J,V_0,V_1$ &1&7&4\\
$D^A$ shares &4&16&4\\
$D^B$ shares &4&14&4\\
\midrule
Total &20&77&30\\
\bottomrule
\end{tabular}
\par
\begin{tabular}{@{}lcrrr@{}}
\multicolumn{5}{c}{\textbf{(b) Side signals for the original mixers}}\\[2pt]
\toprule
Old word & $d_z$ & Inputs & Sibling edges & Expanded side edges\\
\midrule
$A_0(0),A_0(1)$ & $4,2$ &6&14&25\\
$A_1$ &1&2&0&4\\
$B_0$ &3&6&12&28\\
$B_1$ &1&2&0&4\\
$D_0^A,D_1^A$ &3&8&16&48\\
$D_0^B$ &3&4&8&12\\
$D_1^B$ &2&2&2&10\\
$w,v$ & $3,2$ &5&8&6\\
\midrule
Total &&35&60&137\\
\bottomrule
\end{tabular}
\caption{Edges of the shared circuit and side edges into the original
35 mixers. Site families include both sites. The last column excludes
siblings and the extra signal from $q$.}
\label{tab:edges}
\end{table}

Table~\ref{tab:edges} counts the circuit and the original side lists.
For example, each $D_0^A$ has two input shares, each with two siblings.
Their expanded sides have sizes $2+3+2$ and $2+3$ by
\eqref{eq:transp} and \eqref{eq:transmn}. The calculation of the
third share has four arguments. In the table the only common
calculations are the two local groups of four, the two $T$'s
together, and the four helpers together. In particular the sibling
arguments distinguish difference calculations even on the same frame
pair.

There are $5+5\cdot37+20+30=240$ vertices. The hub, tracks, circuit
and side lists contribute respectively
\[
                (1+7)+9\cdot37+(77+30)+(197+6)=651
\]
edges. Each list uses distinct vertices, and the extra six sides
are $p$ at $q$ and $q$ at five mixers. No ordered pair repeats.
Place the sources first, then the hub and $x_s,y_s$, then the
circuit in calculation order, then the $m_s,n_s,r_s$ in that order,
and last the sinks. This proves acyclicity.

\subsection{Counting input vectors}

\begin{lemma}\label{lem:shares}
Suppose all inputs and gate outputs take values in a set of size
$K\ge2$. Fix arbitrary gate functions of their listed arguments.
If on a set $\mathcal U$ of input vectors every input is a function of
its side signals, then $|\mathcal U|\le K^{34+c}$.
\end{lemma}

\begin{proof}
Assume $\mathcal U$ nonempty. First $p$ and then $q$ must be constant on $\mathcal U$,
so we may drop both. For each old word $z$ write $T_z$ for its tuple
of shares and $Z_z$ for its main if present, or $T_z$ otherwise.
Thus $Z_z$ is a function of $T_z$ and the collection of all tuples
identifies the input. Given an old request $S\to z$ and a value
of $Z_S$, list the distinct tuples $T_z$ occurring with this value
in $\mathcal U$. The list has size at most $K^{d_z-1}$. Indeed the siblings
and $Z_S$ determine the missing share, by the side recovery for
an input or the calculation for a gate.

Choose independently for each $z$ a uniformly random ordering of
its possible tuples. Use the \emph{same} ordering in every request
for $z$. Given $Z_S$, predict $Z_z$ by applying its defining function
to the first tuple on the corresponding list. Empty lists can be
assigned any prediction. For fixed orders the distinct vectors
$Z=(Z_z)_z$ on which all predictions are right form a cell for
$\Rlist'$. Every frame, mask and helper takes at most $K$ values.
Only the differences and $w,v$ can have larger ranges. If the cell
is nonempty, apply Lemma~\ref{lem:storage} to its uniform law in
units of $\log K$. In all cases there are at most $K^{9+c}$
correct vectors.

Fix a vector $\zeta$ in the image of $Z$. Let $m_z(\zeta)$ be the
number of distinct $T_z$ on its fibre. All these tuples belong to
every one of the $d_z$ lists at $\zeta$. If the earliest tuple
in their union lies among these $m_z(\zeta)$ tuples, every prediction
for $z$ is correct. This has probability at least
$m_z(\zeta)/(d_z K^{d_z-1})$. Multiplying across $z$ and summing
over $\zeta$ gives
\[
 K^{9+c}\ \ge\
 \sum_\zeta\prod_z\frac{m_z(\zeta)}{d_z K^{d_z-1}}
 \ \ge\ \frac{|\mathcal U|}{K^{25}\prod_z d_z}.
\]
The last inequality uses $\sum_z(d_z-1)=61-36$ and the fact that
the product of the projection sizes dominates each fibre size.
Apply the same bound to $L$ copies of $\mathcal U$ with componentwise maps
over an alphabet of size $K^L$. Taking $L$th roots and sending
$L$ to infinity removes the constant $\prod_z d_z$.
\end{proof}

\subsection{Joint success for an arbitrary code}

Set $K=a^\ell$ and let $\mathcal S$ be the set of successful message
pairs. Denote the incoming words at the hub, $x_s,y_s,n_s$ by
$U,X_s,Y_s,W_s$, respectively, and the word from $r_s$ to $B'$ by
$Q_s$. Use $X,Y,W,Q$ for the corresponding vectors. Absorb any
recoding of a single incoming word into the function at its next
destination. In particular all circuit outputs are functions of
the stated arguments. With $L_s(X)$ the listed side signals, we have
\[
       W_s=f_s(U,L_s(X),Y_s),\qquad Q_s=q_s(W_s,X_s),
\]
where $f_s$ ignores $U$ off the seven hub edges.

On $\mathcal S$, $Q$ determines the message of $B$ and hence $Y$.
Now $Y,W$ determine the message of $A$, so $(W,Q)$ identifies
the pair. Moreover for fixed $U,Q$, the vector $X$ identifies the
pair since it gives $W$ with the aid of $U,Y$.

For each successful pair put
\[
 D=D(W,Q)=\prod_s\bigl|\{z\in\Sigma^\ell:q_s(W_s,z)=Q_s\}\bigr|.
\]
It is positive since $X_s$ belongs to each corresponding set. For
fixed $W$, summing $D(W,Q)$ over all $Q$ counts the $K^{37}$ possible
vectors of preimages once each. Injectivity therefore gives
$\sum_{\mathcal S}D\le K^{74}$.

For the reciprocal sum fix $U,Q$, so that $Y$ is known. On each
track make a table indexed by its local side signals. Compute $W_s$
for that entry and choose a uniformly random preimage of $Q_s$
under $q_s(W_s,\cdot)$, using a default if none exists. Use independent
tables across tracks. For a successful pair the probability that
every table returns the actual $X_s$ is $1/D$. For fixed tables the
correctly guessed vectors satisfy Lemma~\ref{lem:shares}, and within
this class they identify distinct pairs. Taking expectations and
summing over at most $K^{38}$ classes gives
$\sum_{\mathcal S}1/D\le K^{38+34+c}$. Cauchy--Schwarz gives the
first bound below. For the second divide $|\mathcal S|$ by $a^{2k}$.
\[
 |\mathcal S|^2\le
 \Big(\sum_{\mathcal S}D\Big)\Big(\sum_{\mathcal S}1/D\Big)
 \le K^{146+c},\qquad
 \success\le a^{(73+c/2)\ell-2k}.
\]

\paragraph{Randomized codes.}
Both success bounds in Theorem~\ref{thm:main} allow private or shared
randomness of finite support, independent of the messages. Collect the
possibly correlated choices in one seed. Each seed value fixes a
deterministic code with the same alphabet and lengths. Averaging its
joint success probability preserves the bound.

\subsection{Sending both messages}

Use the blocks of Section~\ref{sec:construction}. On every track
$A$ sends $X_s$ and $B$ sends $Y_s$. Initially allocate one fresh
message symbol to every coordinate of each transmission. We will
reduce the number of symbols needed on the extra tracks. The
splitters $x_s,y_s,n_s$ copy their inputs. Each mixer $m_s$ computes
a value $Z_s$ from its side and any hub transmission, then sends
$W_s=Z_s+Y_s$. Thus $A'$ obtains $Z_s$ by subtraction. Normally
$Z_s=X_s$ and $r_s$ sends $Q_s=W_s-X_s$, so $B'$ receives $Y_s$.
The task is to fit the information required for these operations
through the single edge into the hub.

\paragraph{The 35 original tracks.}
Use blocks of width $t$ and interpret each old word as the sum of
its shares. Each main gate adds the shares of its frame. The masks
are computed as in the integer construction. Each difference gate
computes the difference from its two frames and subtracts all the
siblings of its output share. The helper gates sum the shares of
$w,v$ and use only their first $y,b$ coordinates respectively,
where $b=t-y/2$. Thus all gate functions use just the stated
arguments.

For arbitrary inputs the only constraints needed to realize a cell
point are that the sum of the $w$ shares vanish on the last $t-y$
coordinates and the sum of the $v$ shares vanish on the last $y/2$.
Indeed all frame shares may be chosen freely and the computed
difference shares enforce the required sums for any sibling values.
Each of the
\[
                       (t-y)+y/2=b
\]
possibly nonzero sums is called a residual. Setting them to zero
by changing one share in each payload bundle leaves every gate
unchanged. No input share of a frame or difference has a raw payload
share on its side list. Its side signals therefore agree with this
corrected point. Its mixer can apply the old request decoder to
the expanded side, adding shares where needed, then subtract its
siblings to recover $X_s$.

The five payload mixers recover the active part of their bundle sum
from $I$, $J$, $(V_0,V_1)$, $V_0$ or $V_1$ according to their
request. With the residuals from the hub they can restore the rest
and subtract their siblings as well. Thus $b$ hub symbols suffice
for the original tracks. In ordinary operation the extra tracks
$p,q$ also use the hub, sending $X_p,X_q$ through it at a cost of
two symbols per position.

\paragraph{Two ways to save two hub symbols.}
Use $\alpha,\beta$ for independent symbols of $A$ and $\xi,\zeta$ for
symbols of $B$. All ordered pairs below are in track order $(p,q)$.
We change the operation at selected positions, leaving the
other positions in ordinary operation.

\emph{Short mode.}
Take $X=(\alpha,\alpha)$, $Y=(\xi,\zeta)$ on these two tracks and send
neither extra symbol to the hub. Set $Z=(0,\alpha)$ using the
edge from $x_p$ to $m_q$, and send $Q=(W_p,W_q-X_q)=(\xi,\zeta)$.
Sink $A'$ reads $\alpha$ from $Z_q$. This costs $A$ one message
symbol.

\emph{Long mode.}
Choose a distinct residual $\rho=\sum_{s\in R}X_s$ for this use, where
$R$ indexes all shares of one payload at the chosen coordinate.
That coordinate need not coincide with the selected position on
the extra tracks, since vertices process full words. Take
$X=(\alpha,\beta)$, $Y=(\xi,0)$ on the extra tracks and send
\[
                     u=\alpha+\beta+\rho
\]
through the hub in place of $\alpha,\beta,\rho$. Set
$Z=(u,u-\alpha)$ using the side of $q$, and write
$z=u-\alpha=\beta+\rho$. Send
$Q=(W_p-X_p,W_q)=(\xi+z,z)$. At the chosen payload coordinate each
mixer $m_s$ for $s\in R$ knows $\beta$ from $x_q$ and uses its
siblings to compute the first expression below. The corresponding
processor $r_s$ performs its usual subtraction.
\[
 Z_s=-\beta-\sum_{h\in R\setminus\{s\}} X_h=X_s-z,
 \qquad Q_s=W_s-X_s=Y_s-z .
\]
Sink $B'$ reads $z$, subtracts it to get $\xi$ and adds it back to
each affected $Q_s$ to get $Y_s$. Sink $A'$ sees $u,z$ after
subtracting $Y$. It obtains $\alpha=u-z$, restores each affected
$X_s=Z_s+z$, sums them to find $\rho$, then takes $\beta=z-\rho$.
This costs $B$ one message symbol. All signs work over the integers.

\paragraph{Balancing the two sessions.}
Use four copies of the width-$t$ block. At disjoint positions on
the extra tracks use each mode $b+t$ times. Since $t/2\le b\le t$,
we have $2(b+t)\le4t$ positions needed and $b+t\le4b$ distinct
residuals needed. The hub load becomes
\[
                     4b+8t-4(b+t)=4t.
\]
The hub copies that word to the seven designated mixers. Each source
sends $37(4t)-(b+t)$ independent symbols and the common rate is
\[
             37-\frac{b+t}{4t}=\frac{73}{2}+\frac{y}{8t}
                    \longrightarrow \frac{73}{2}+\frac c4 .
\]
These are integer codes. Conversely joint error $\eta<1$ implies
$2k\le(73+c/2)\ell-\log_a(1-\eta)$. As for $\netG$, this bounds
every limiting reliable rate.
Both networks
therefore have the claimed three suprema. The success bounds also
give exponential decay in $\ell$ at a fixed positive gap above
capacity. Both capacities are irrational, whereas every finite
rate is rational.

\subsection{Short blocks}

The padding block $t=b=1$ with one short operation uses one hub
symbol. It sends 36 symbols from $A$ and permits 37 from $B$,
so we fix one of the latter to zero. Two such padding blocks
with one short and one long operation in total use $6-4=2$
hub symbols and send 73 symbols per source. At $t=7$, $y=4$,
$b=5$, use three short and three long operations. They fit in
seven positions with three distinct residuals, use $5+14-12=7$
hub symbols and send $37\cdot7-3=256$ symbols per source.

At width 26, two blocks of width seven and six of width two send
$2\cdot256+6\cdot73=950$ symbols per source. The upper bound is
$\lfloor26(583+\sqrt5)/16\rfloor=951$. Section~\ref{sec:asymmetric}
supplies the missing symbol.

\subsection{The full two-pair rate region}\label{sec:region}

How much faster can $A$ send if $B$ slows down? The sum bound alone
would allow $A$ to send at rate 37 while $B$ sends at rate $36+c/2$.
In fact at rate 37 for $A$, the largest rate for $B$ is 36.
The two extra tracks account for this asymmetry.
For comparison, anadim \cite[Theorem~5a, Sec.~4.3]{anadim}
determines the full two-session region of a network with acyclic padding.

Fix a finite alphabet $\Sigma$ of size $a\ge2$. Give $A,B$ independent
uniform words of lengths $m,n\ge0$ and take edge width $\ell>0$.
The rate pair is $(R_A,R_B)=(m/\ell,n/\ell)$. To use the same code interface,
pad both words to length $m+n$ with a fixed letter and require both
full padded words back. Test only the resulting rectangle of inputs.
An unequal-length code can ignore the suffixes at the sources and
append them at the sinks. Conversely, padding before encoding and
taking prefixes after decoding preserves every success. Both operations
are linear with zero padding over a field.

\begin{theorem}\label{thm:region}
For $\netH$ the closure of zero-error rate pairs is the polygon
\[
 0\le R_A,R_B\le37,\qquad R_A+R_B\le73+c/2,\qquad 2R_A+R_B\le110.
\]
It is also the set of limiting rate pairs with joint error tending to
zero on $\Sigma$, and, over each fixed finite field, the closure of
zero-error vector-linear rate pairs. The largest sum in the polygon
is $73+c/2$. The point $(36+c/2,37)$ is an extreme point.
\end{theorem}

\begin{proof}
Write $K=a^\ell$ as before and let $\mathcal S$ consist of the
successful pairs in the rectangle. The bound
$|\mathcal S|\le K^{73+c/2}$ used no equality of message lengths.
For fixed $B$ message, $W$ identifies the first message. For fixed
$A$ message, $Q$ identifies the second. Thus
$|\mathcal S|\le K^{37}\min(a^m,a^n)$.

\paragraph{Counting twice on the extra tracks.}
Fix a second message $\sigma$ and let $\mathcal S_{\sigma}$ be its fibre.
Write $P_{\sigma}$ for the set of pairs $(W_p,X_p)$ on this fibre.
For each value $w$ of $W_p$ let $N_w$ be the number of successes
there and $u_w,v_w$ the respective numbers of distinct $U,X_p$ there.
Since $p$ has no side signals, $\sigma,U$ determine $W_p$. Hence
$\sum_w u_w\le K$, and $\sum_w v_w=|P_{\sigma}|$.
The only side signal of $q$ is $X_p$, so $W_q$ has at most
$\min(K,u_wv_w)$ values in that class. The other 35 entries of $W$
give
\[
 N_w\le K^{35}\min(K,u_wv_w),\qquad
 |\mathcal S_{\sigma}|^2\le K^{71}\Big(\sum_w u_w\Big)\Big(\sum_w v_w\Big)
 \le K^{72}|P_{\sigma}|
\]
by Cauchy--Schwarz. Each pair $(W_p,X_p)$ fixes $Q_p$. The 36
remaining entries of $Q$ then determine $\sigma$, so
$\sum_{\sigma} |P_{\sigma}|\le K^{38}$. Cauchy--Schwarz again gives
\[
 |\mathcal S|^2\le a^n\sum_{\sigma}|\mathcal S_{\sigma}|^2\le a^n K^{110}.
\]
Thus the joint success probability $P=|\mathcal S|/a^{m+n}$ satisfies
\[
 P\le\min\{a^{37\ell-m},a^{37\ell-n},a^{(73+c/2)\ell-m-n}\},
 \qquad P^2\le a^{110\ell-2m-n}.
\]
Taking logarithms and dividing by $\ell\ge1$ gives all four upper
bounds in the limit as $P\to1$.

\paragraph{Allocating the two modes.}
Suppose a layout of width $\ell$ has $d=\ell-2j$ residuals.
We can send any nonnegative lengths satisfying
\[
 m+j\le37\ell,\qquad n\le37\ell,\qquad m+n\le73\ell+j.
\]
Use $h=\min(d,37\ell-n)$ long operations and $s=\ell-j-h$ short
ones. Indeed $s\ge j\ge0$, there are enough residuals, and
$d+2\ell-2(s+h)=\ell$. The inequalities give $m+s\le37\ell$ and
$n+h\le37\ell$. Fill unused message positions with zeros.

Take a width-$t$ string block with $t-u$ residuals, so $u/t\to c$
along the construction. At width $\ell=2tL$ use $r$ double copies
and fill the remaining positions with width-one padding blocks.
This gives $j=ur$ for any $0\le r\le L$.
For a point $(R_A,R_B)$ in the polygon and $\delta>0$, choose $t$ with
$u/(2t)>c/2-\delta$ and $L$ large enough that $\delta\ell>u+1$.
Put
\[
 m=\lfloor R_A\ell\rfloor,\qquad
 n=\max(0,\lfloor(R_B-\delta)\ell\rfloor).
\]
Choose the largest $r\le L$ with $m+ur\le37\ell$. If $n=0$ the
sum condition is automatic. If $n>0$ and $r=L$, it follows from
$R_A+R_B\le73+c/2$. Otherwise $j>37\ell-m-u$ and
$2m+n\le110\ell-\delta\ell$, so again $m+n\le73\ell+j$.
Letting $\delta$ tend to zero gives the desired pair. The same integer
operations work over every cyclic alphabet and every finite field.

Finally $(36+c/2,37)$ meets the two independent bounds on the sum
and on $R_B$ with equality and satisfies the other bounds. It is
therefore an extreme point attaining the maximum sum. Both the sum
and the first coordinate there are irrational. No finite zero-error
block attains that sum.
\end{proof}

\subsection{Exact lengths through width 122}\label{sec:asymmetric}

The extra symbol at width 26 comes from treating the two sites
differently. Only site zero has to satisfy the two requests
\eqref{eq:boundary}. We can put five entries of $A_0$ beside eight
entries of $w$ in $J$, provided the other eight entries of $A_0$
are visible in $P_1$ and recoverable from $I,M_0$.

\paragraph{A width-13 block.}
Here is the entire layout. Lower-case letters in the next two tables
name local coordinate groups. A subscript in parentheses gives the
length, an unmarked letter is one symbol and each star is a fresh
suffix filling the frame to length 13. All frame entries are free.
{\abovedisplayshortskip=\abovedisplayskip
\belowdisplayshortskip=\belowdisplayskip
\[
\begin{array}{c|llll}
\text{site}& A_0 & B_0 & A_1 & B_1\\ \hline
0 &(a_{(5)},d,e,r_{(6)})&(b_{(5)},\chi_{(3)},f,g,s_{(3)})&
(h_{(2)},*)&(i_{(3)},*)\\
1 &(j_{(2)},u_{(11)})&(k_{(2)},\lambda,t_{(10)})&(o,*)&(p,*)
\end{array}
\]}%
Write $i_{12}$ for the first two coordinates of $i$ and $i_3$ for
the last, and similarly for $\chi$. Each row gives the two differences followed by the
images to subtract from the targets $A_{1-i'},A_{i'},B_{1-i'}$
of $P_{i'},M_{i'},N_{i'}$, respectively, where the row index is
(site, $i'$). The arrow points to the slots to fill. All unspecified
image entries and difference suffixes are zero. A bar extends a
group on the right with zeros to the indicated length.
{\abovedisplayshortskip=\abovedisplayskip
\belowdisplayshortskip=\belowdisplayskip
\[
\begin{array}{c|ll|lll}
 &D^A&D^B&P&M&N\\ \hline
00 &(d-o,a,e,r)&(f-p,b,\chi,g,s)&h\gets(e,g)&
 (a,d,e,r)\gets(b,f,g,\bar s)&i\gets\chi\\
01 &h&(i,k,\lambda)&a\gets(h,i)&h\gets i_{12}&g\gets i_3\\
10 &(j-h,u)&(k-i_{12},\lambda-i_3,t)&0&
 (j,u)\gets(k,\bar t)&p\gets\lambda\\
11 &o-e&(p-g,b,\chi,f)&j\gets(o,p)&o\gets p&0
\end{array}
\]}%
In $T$ subtract from the opposite $B_0$ the image
$(k,\lambda)\gets\chi$ at site zero and $f\gets\lambda$ at site one.
For $w$ leave positions 1 through 8 free. For $v$ leave positions
1 through 4 and 9 through 13 free. Set the remaining positions to
zero. Denote the free tuples by $W,Z$ and take
\[
 I=(W,f,g,s),\qquad J=(W,a),\qquad V_i=(Z,W^{(i)})\quad(i=0,1),
\]
where $W^{(0)},W^{(1)}$ are the two halves of $W$.

\paragraph{Why the requests hold.}
As in Section~\ref{sec:construction}, subtract two assignments and set
the side words of the request under consideration to zero.
The differences and local masks use the specified frames.
In \eqref{eq:m}, $P_{1-i'}$ and its image inputs restore $A_{i'}$,
and $M_{i'}$ and $B_{i'}$ do the same. In \eqref{eq:t}, each
$N_1,B_1$ restores its local $B_0$, so the modified side list
suffices for $T$. Adding back the image recovers the opposite frame.

For clarity the next display gives the target entries after setting
just the two indicated masks to zero in each of
\eqref{eq:transp} and \eqref{eq:transmn}. We omit zero entries.
The rows have the same order as above.
{\abovedisplayshortskip=\abovedisplayskip
\belowdisplayshortskip=\belowdisplayskip
\[
\begin{array}{c|lll}
 &P,P'\ \text{zero}&M,M'\ \text{zero}&N,N'\ \text{zero}\\ \hline
00 &(e,g)&(f-p,b,g,\bar s)&\chi\\
01 &(h,i)&i_{12}&(-\lambda,i_3)\\
10 &0&(k-i_{12},\bar t)&\lambda-i_3\\
11 &(o-e,p-g)&p-g&(-\chi_{12},-\chi_3)
\end{array}
\]}%
The two differences of the row kill the first column, and $D^B$
alone kills the other two. In \eqref{eq:headp}, $N_0,B_0$ give $B_1$.
The opposite $P_1,A_0$ give $(o,p)$ or $(h,i)$, so the two initial
differences recover the local frames. In \eqref{eq:headm} vanishing
$T,N_0$ give $(k,\lambda)=\chi=i$ and $t=0$ at site zero. At site
one they give $f=\lambda=p$ with all other entries of the opposite
$B_0$ zero. Thus the required opposite difference vanishes.
For the last request $M_0,A_0$ give $(b,f,g,s)$ or $(k,t)$, and
$T,B'_0$ give $\chi$ or $\lambda$. The helpers satisfy
\eqref{eq:ij} and \eqref{eq:v} by projection. In \eqref{eq:boundary},
$J$ gives $a$, while $P_1$ gives $d,e,r$ directly. Alternatively
$I$ gives $f,g,s$ to remove their contributions in $M_0$.

\paragraph{Packing the blocks.}
The same share construction now uses the indicated free positions
for $w,v$. Their disjoint zero positions give $5+4=9$ residuals.
Use two copies together, with 11 short and 11 long operations.
The hub load is $18+52-44=26$ and each source sends
$37\cdot26-11=951$ symbols, even over a binary alphabet.

More generally, for $1\le\ell\le122$ and nonnegative integer lengths
$m,n$, there is a single integer construction at that width exactly
when $(m/\ell,n/\ell)$ lies in the polygon of Theorem~\ref{thm:region}.
Necessity follows by using the binary alphabet. For sufficiency put
$j=\max(0,m+n-73\ell)$. The individual and weighted bounds give
$m+j\le37\ell$ and $n\le37\ell$. By the sum bound,
\[
 j\le c\ell/2<17\ell/110,\qquad 17(13j-2\ell)<j.
\]
Thus $j\le18$. If $j\le17$, integrality gives $13j\le2\ell$.
For $j=18$ the same follows because $13j-2\ell$ is even.
Use $\lfloor j/2\rfloor$ blocks of width 13 and, for odd $j$, one
of width seven. They occupy $\lceil13j/2\rceil\le\ell$ slots.
With padding the residual count is $\ell-2j$. The allocation in
Section~\ref{sec:region} gives both lengths. In particular taking
$m=n=\lfloor(583+\sqrt5)\ell/16\rfloor$ satisfies all the bounds,
since three times the common capacity is less than 110.
This completes Theorem~\ref{thm:main}.

At width 123 the upper bound of 4499 symbols per source would
require $j=19$. Nine blocks of width 13 and one of width seven need
124 slots. Whether 4499 is attainable at width 123 is not decided here.

\section{Which numbers occur?}
In this section $C(N)$ is the common zero-error capacity of a finite
noiseless network $N$ in the model of Section~1, taking the supremum
over all finite alphabets of size at least two. We include the rate
zero by allowing empty
messages. For comparison, Cannons et al.\ \cite[Theorem~V.1]{cdfz}
realize every nonnegative rational as a routing capacity in their model.

\begin{theorem}\label{thm:scaling}
For every positive rational $q$ and every $N$, some simple acyclic
unit-edge network has capacity $qC(N)$. In particular every interval
$(a,b)$ with $0\le a<b$ contains an irrational capacity.
With two unicast pairs one can realize $nC(\netH)+m$ for all integers
$n\ge1$ and $m\ge0$.
\end{theorem}

\begin{proof}
We use lanes between vertices. Each lane is a path of two unit edges
through its own new relay, so the graph remains simple. The relay can
copy its input. Conversely the first word on the path determines the
second, so the head can simulate the relay. This also lets us replace
an old edge by a single lane without changing capacity.

\paragraph{Multiplication.}
For a positive integer $n$, replace each edge by $n$ lanes.
Running $n$ copies in parallel turns
a $(k,\ell)$ code into an $(nk,\ell)$ code. In reverse, bundle the
$n$ lane words into one word of length $n\ell$ on each old edge
to obtain a $(k,n\ell)$ code from a $(k,\ell)$ code.
Thus the capacity is multiplied by $n$.

\paragraph{Division.}
For a positive integer $d$, make the old terminals internal vertices.
Attach $d$ new sources to each old source and $d$ new sinks to each
old sink. If sink $t$ requested source $i$, new sink $(t,j)$
requests new source $(i,j)$ for $1\le j\le d$.
Use $|V(N)|$ lanes for each attachment, directed towards the old
source or away from the old sink.

Run one copy of a $(k,\ell)$ code per part at total width $d\ell$.
Each attachment can carry its entire $k$-letter message, since the
incoming words at any old sink determine its demand and hence
$k\le |V(N)|\ell$. This gives rate $k/(d\ell)$ per new source.
Conversely, given a $(k,\ell)$ code on the new network, group the
$d$ independent words at each old source. It can simulate all its
incoming attachments. Each old sink can simulate its outgoing
attachments and recover all $d$ parts. This gives rate $dk/\ell$
on $N$, proving division by~$d$.

Composing the operations realizes $q=n/d$. Choose a rational $q$
strictly between $a/C(\netG)$ and $b/C(\netG)$. Then $qC(\netG)$
is irrational and lies in the required interval.

\paragraph{Keeping two pairs.}
After multiplying $\netH$ by $n$, add $m$ direct lanes from each
source to its own sink. These lanes carry $m\ell$ extra letters per
source in addition to those carried by the multiplied network.
For the converse take any $(k,\ell)$ code on the enlarged
network over an alphabet of size $a$. If $k\ge m\ell$, the tuple of
direct words from each source depends only on its own message and
takes at most $a^{m\ell}$ values. Some value therefore occurs on a set
of at least $a^{k-m\ell}$ messages. Choose these sets independently.
Embed a word of length $k-m\ell$ into each set and supply the fixed
direct words to the corresponding decoder. Removing the direct lanes
now leaves a zero-error code of rate $k/\ell-m$ on the multiplied
network. If $k<m\ell$, the upper bound already follows from
nonnegativity. Taking suprema proves the formula.
\end{proof}

\paragraph{A limit of finite linear programs.}
Dougherty, Freiling and Zeger \cite[Corollary~VI.3]{dfzlp} showed that
Shannon inequalities and network constraints need not determine coding
capacity. Chan and Grant \cite[Sec.~V, Proposition~5 and Implications~3--4]{cg}
used a theorem of Mat\'u\v{s} on information inequalities to show that
no polyhedral outer bound is tight for their joint region of source
rates and link capacities on a fixed topology. Here all link capacities
are fixed at one and we ask for a single common capacity.

\begin{corollary}\label{cor:lp}
Let $C$ be the common zero-error capacity of either $\netG$ or $\netH$.
Let $P=\{z\in\mathbb R^d:Dz\le b\}$ have finitely many inequalities,
with $D,b$ rational, and let $r$ be a rational linear form. Suppose
that for every zero-error code of positive message length on the chosen
network some $z\in P$ has $r(z)$ equal to its rate. Then $r(z)>C$
for some $z\in P$.
\end{corollary}

\begin{proof}
Otherwise $C$ would be the supremum of $r(P)$, since the
positive rates approach $C$. Eliminate the coordinates of $z$ from
$Dz\le b$ and $t=r(z)$ by pairing each lower bound with each upper
bound on the coordinate being eliminated. This leaves finitely many
rational inequalities in $t$. A nonempty set of this form bounded
above has a rational maximum, contradicting Theorem~\ref{thm:main}.
\end{proof}

This applies in particular to any such outer bound formed from a fixed
finite list of rational linear information inequalities, even with
finitely many auxiliary variables.

\paragraph{Beyond rational scaling.}
Ganz \cite[Theorem~A]{ganz2} constructs a countable real closed field
$F$ of infinite transcendence degree. Consider the values
$\alpha\in F\cap[0,1]$. Each such value is realized as the difference
between an integer $N$ and the fractional graph rank of a finite simple graph.
For the fractional Haemers bound this holds over every finite field
of odd characteristic. A rank bound alone gives no converse for arbitrary
encoders.

\paragraph{Which entropy optima give broadcast rates?}
The two noncomputable optima below do not directly supply the input
to Nunley's reduction \cite[eq.~(1) and Theorem~1]{nunley}. It gives
broadcast rate $a_0-b_0R$ for rational $a_0,b_0$ with $b_0>0$, where
$R=\max_{h(E)=1}\min_i F_i(h)$ for rational linear forms $F_i$ on the
closure of the entropy vectors of finite laws. Here $E$ indexes all
variables and $h(S)$ is joint entropy on $S$.

O'Keefe \cite[Theorems~B and~4.1, Corollary~4.4]{okeefe} fixes
$h(Z)=1$ for one variable. In the noncomputable example the generating
points have rational scores, so finite convex combinations and cost
increases cannot attain the supremum. By compactness a bounded
maximizing subsequence would attain it in the limit. Thus $h(E)\to\infty$
and the score divided by $h(E)$ tends to zero along maximizing sequences.
Chen \cite[Corollary~8 and Sec.~6.1]{chen} fixes $h(E)=1$ and imposes
functional dependencies and marginal independences. The noncomputable
maximum of $h(Y)$ is approximable
from above, whereas enumerating finite codes approximates zero-error
capacity from below. Equality would make the value computable.

Chen \cite[Theorem~12]{chen} also realizes every positive real
approximable from below as the least $d$ with $H(Y)\le d\,p_\Sigma$
for all finite laws. Here $p_\Sigma$ sums dependency and independence
costs. Fixing joint entropy leaves this denominator free, so these
ratios do not directly give Nunley's normalized maximum.

In our networks the same recursion bounds every code and, read
backwards, builds codes approaching the bound. One irrational value
then gives a dense set by rational scaling. Which nonnegative real
numbers occur as common coding capacities of finite noiseless acyclic
networks with unit edges? Which occur with two unicast pairs?

\titleformat{name=\section,numberless}{\large\bfseries\color{ink}}{}{0pt}%
  {\raisebox{\baselineskip}[0pt][0pt]{\pdfbookmark[1]{Methods and verification}{methods}}}
\section*{Methods and verification}
The author chose the problem, set the goals and the standard of proof, led the research strategy, and built and directed the multi-agent pipeline in which AI systems worked out most of the arguments and wrote the Lean proof. The author takes responsibility for the paper. Trust in the formal results rests on the formal definitions and the Lean kernel.
Lean~4 proves Theorems~\ref{thm:main}, \ref{thm:region}
and~\ref{thm:scaling}, Lemmas~\ref{lem:storage} and~\ref{lem:shares},
and Corollary~\ref{cor:lp}. The proofs use only the standard axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The comparisons with other manuscripts in Section~5 are not formalized.

Import \texttt{NetworkCoding}. See \texttt{THEOREMS.md} for the full map.
Reliable sequences use a fixed alphabet. In Lemma~\ref{lem:storage} a word
is one message in a broadcast cell. In Lemma~\ref{lem:shares} the second
alphabet accommodates tuples of shares, keeping one share as the unit.
Theorem~\ref{thm:region} also holds in the \texttt{TwoPair.Region.Separate}
namespace, which proves both translations between input models.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declarations\\
\midrule
Theorem~\ref{thm:main}, broadcast and two pairs &
  \texttt{GroupNetwork.group\_network\_capacity}, \texttt{two\_pair\_capacity}\\
\texttt{TwoPair}, widths 1--25 and 26 (951) &
  \texttt{width\_floor}, \texttt{width\_twenty\_six}\\
\texttt{TwoPair}, common and unequal, 1--122 &
  \texttt{width\_floor\_extended}, \texttt{Region.realizes\_iff\_polygon}\\
Both networks, all alphabets, finite seeds &
  \texttt{capacity}, \texttt{randomized\_success\_bound}\\
Lemma~\ref{lem:storage}, frame deficit in both proofs &
  \texttt{entropy\_bound\_slack}\\
Lemma~\ref{lem:shares}, counting & \texttt{TwoPair.Sheet.bound}\\
Theorem~\ref{thm:region}, \texttt{TwoPair.Region} &
  \texttt{exact\_region}, \texttt{reliable\_region}, \texttt{linear\_region}\\
Theorem~\ref{thm:scaling}, scaling and density in \texttt{Network} &
  \texttt{exists\_capacity\_rat}, \texttt{exists\_irrational\_capacity\_between}\\
Two pairs, counts and demand bijection &
  \texttt{TwoPair.exists\_affine\_capacity}\\
Corollary~\ref{cor:lp}, both networks & \texttt{capacity\_lt\_finiteLP}\\
\bottomrule
\end{tabular}
\end{center}

\titleformat{name=\section,numberless}{\large\bfseries\color{ink}}{}{0pt}%
  {\raisebox{\baselineskip}[0pt][0pt]{\pdfbookmark[1]{References}{references}}}


\small
\begin{thebibliography}{20}
\setlength{\itemsep}{1.4pt}
\bibitem{cdfz}
Jillian Cannons, Randall Dougherty, Chris Freiling and Kenneth Zeger.
\emph{Network Routing Capacity}.
IEEE Transactions on Information Theory, 52(3), 777--788, 2006.
\doi{10.1109/TIT.2005.864474}.

\bibitem{dfz}
Randall Dougherty, Chris Freiling and Kenneth Zeger.
\emph{Unachievability of Network Coding Capacity}.
IEEE Transactions on Information Theory, 52(6), 2365--2372, 2006.
\doi{10.1109/TIT.2006.874405}.

\bibitem{compute}
Rathinakumar Appuswamy, Massimo Franceschetti, Nikhil Karamchandani and Kenneth Zeger.
\emph{Network Coding for Computing: Cut-Set Bounds}.
IEEE Transactions on Information Theory, 57(2), 1015--1030, 2011.
\doi{10.1109/TIT.2010.2095070}. arXiv:0912.2820.

\bibitem{linearcompute}
Rathinakumar Appuswamy, Massimo Franceschetti, Nikhil Karamchandani and Kenneth Zeger.
\emph{Linear Codes, Target Function Classes, and Network Computing Capacity}.
IEEE Transactions on Information Theory, 59(9), 5741--5753, 2013.
\doi{10.1109/TIT.2013.2252052}. arXiv:1101.0085.

\bibitem{ganz1}
David Ganz. \emph{Algebraically independent projective ranks and fractional
Haemers bounds}. \href{https://hexagonmath.org/pdf/2612.09264}{Hexagon 2612.09264}, 2026.

\bibitem{ganz2}
David Ganz. \emph{Real algebraic closure and universality of fractional graph
ranks}. \href{https://hexagonmath.org/pdf/2612.09426}{Hexagon 2612.09426}, 2026.

\bibitem{chen}
Ruiyang Chen. \emph{Universal linear images of entropy and rank cones}.
\href{https://arxiv.org/abs/2612.24922v1}{arXiv:2612.24922v1}, 2026.

\bibitem{nunley}
Joshua Nunley. \emph{Polynomial-size index graphs for entropy objectives}.
\href{https://hexagonmath.org/pdf/2612.05511}{Hexagon 2612.05511}, 2026.

\bibitem{okeefe}
O'Keefe (devinokeefe). \emph{Support Profiles and Finite Attainment
in Entropy Optimization}. 2026.
\href{https://github.com/devinokeefe/information-theory/blob/a3a27e26e59063f78e658ed9d396414795594d3e/papers/entropy-optimization/universal-sections-and-noncomputable-optima.pdf}{GitHub, devinokeefe/information-theory, rev.~a3a27e26}. Accessed 31 December 2026.

\bibitem{pengwu}
Qian Peng and Peiwei Wu. \emph{A Zero-Error Gap for Two Unicast Pairs
in a Noiseless Directed Acyclic Network}.
\href{https://hexagonmath.org/pdf/2612.11064v1}{Hexagon 2612.11064v1}, 2026.

\bibitem{anadim}
anadim. \emph{Undecidable thresholds for noiseless multiple unicast and
uncomputable capacities in noisy networks}. 2026.
\href{https://github.com/anadim/information-theory/blob/afdd40a1ec3bff310383716546e023a02926839b/multi-user-channels/network-coding/manuscript/PAPER-NETWORK-CODING.md}{GitHub, anadim/information-theory, rev.~afdd40a1}. Accessed 31 December 2026.

\bibitem{acly}
Rudolf Ahlswede, Ning Cai, Shuo-Yen Robert Li and Raymond W. Yeung.
\emph{Network Information Flow}. IEEE Transactions on Information Theory,
46(4), 1204--1216, 2000. \doi{10.1109/18.850663}.

\bibitem{birk}
Yitzhak Birk and Tomer Kol.
\emph{Coding On Demand by an Informed Source (ISCOD) for Efficient
Broadcast of Different Supplemental Data to Caching Clients}.
IEEE Transactions on Information Theory, 52(6), 2825--2830, 2006.
\doi{10.1109/TIT.2006.874540}.

\bibitem{by}
Ziv Bar-Yossef, Yitzhak Birk, T.~S. Jayram and Tomer Kol.
\emph{Index Coding With Side Information}. IEEE Transactions on
Information Theory, 57(3), 1479--1494, 2011. \doi{10.1109/TIT.2010.2103753}.

\bibitem{bkl}
Anna Blasiak, Robert Kleinberg and Eyal Lubetzky.
\emph{Broadcasting With Side Information: Bounding and Approximating
the Broadcast Rate}. IEEE Transactions on Information Theory,
59(9), 5811--5823, 2013. \doi{10.1109/TIT.2013.2264472}.
See also \emph{Index coding via linear programming},
\href{https://arxiv.org/abs/1004.1379v2}{arXiv:1004.1379v2}, 2011.

\bibitem{erl}
Michelle Effros, Salim El Rouayheb and Michael Langberg.
\emph{An Equivalence Between Network Coding and Index Coding}.
IEEE Transactions on Information Theory, 61(5), 2478--2487, 2015.
\doi{10.1109/TIT.2015.2414926}.

\bibitem{katw}
Sudeep Kamath, Venkat Anantharam, David Tse and Chih-Chun Wang.
\emph{The Two-Unicast Problem}. IEEE Transactions on Information Theory,
64(5), 3865--3882, 2018. \doi{10.1109/TIT.2016.2628797}.
Theorem numbering follows \href{https://arxiv.org/abs/1506.01105v1}{arXiv:1506.01105v1}.

\bibitem{bc}
Boris Bukh and Christopher Cox. \emph{On a Fractional Version of Haemers' Bound}.
IEEE Transactions on Information Theory, 65(6), 3340--3348, 2019.
\doi{10.1109/TIT.2018.2889108}. \href{https://arxiv.org/abs/1802.00476v2}{arXiv:1802.00476v2}.

\bibitem{dfzlp}
Randall Dougherty, Chris Freiling and Kenneth Zeger.
\emph{Networks, Matroids, and Non-Shannon Information Inequalities}.
IEEE Transactions on Information Theory, 53(6), 1949--1969, 2007.
\doi{10.1109/TIT.2007.896862}.

\bibitem{cg}
Terence Chan and Alex Grant. \emph{Dualities Between Entropy Functions and
Network Codes}. IEEE Transactions on Information Theory, 54(10), 4470--4487,
2008. Numbering follows \href{https://arxiv.org/abs/0708.4328v1}{arXiv:0708.4328v1}.
\end{thebibliography}
\end{document}